\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\setlist{itemsep=1pt,topsep=3pt}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\T}{\mathsf{T}}
\definecolor{okblue}{HTML}{0072B2}
\definecolor{okverm}{HTML}{D55E00}

\title{Synchronizing Spiking Networks\\ Whose Neurons Have Their Own Clocks}
\hypersetup{pdftitle={Synchronizing Spiking Networks Whose Neurons Have Their Own Clocks},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In the node-delay model of spiking networks every neuron has its own clock: it collects spikes during a round of at most $T$ seconds, whose length an adversary chooses, and fires at the end of the round. A synchronizer turns a network with a common clock into one with the same firing pattern, phase by phase, for all round lengths. For $n$ threshold gates with in-degree at most $\Delta$, a synchronizer with $\widetilde O(T^8\operatorname{poly}(\Delta)\,n)$ neurons and $\widetilde O(T^{10}\log\Delta)$ seconds per phase was known. For networks with $m$ edges and weights of $\beta$ bits our results are:
\begin{itemize}[leftmargin=1.5em]
\item There is a synchronizer with $O(T^3+T^2n+T\log(\Delta\beta)+(m+n)(\beta+\log\Delta))$ neurons and $O(T^4+T^2\log(\Delta\beta))$ seconds per phase.
\item If spikes also need between $1$ and $L$ seconds to arrive, $O(T(T+L)^2+T(T+L)n+(T+L)\log(\Delta\beta)+(m+n)(\beta+\log\Delta))$ neurons and $O(T(T+L)^3+(T+L)^2\log(\Delta\beta))$ seconds are enough.
\item If outputs take turns and share a pool of neurons, $O(n+T^2(T+L)^2)$ neurons are enough for bounded $\Delta$ and $\beta$, with longer phases.
\item Networks of probabilistic gates are simulated for $r$ rounds up to an error $\varepsilon$ with $O(n(\beta+\log\Delta)\log(rn/\varepsilon))$ further neurons and in the same time.
\end{itemize}
\end{abstract}

\section{Introduction}

Most theoretical work on spiking neural networks lets all neurons act in common rounds. In a real network the time between two spikes differs from neuron to neuron. The node-delay model of~\cite{HPP} describes this: a neuron adds up the spikes that arrive during its round and fires at the end of the round if the sum reaches its threshold. The rounds of different neurons have different lengths, at most $T$ seconds, and the network must work for all of them. A neuron keeps no record of earlier rounds, apart from what it sends to itself.

The synchronizer of~\cite{HPP} for this model goes through a second model, in which the edges have latencies of up to $5T^2$ rounds. It was noted there that a more direct approach should give a considerably better dependence on $T$. We give a direct construction. Table~\ref{tab} lists the bounds, which are new to our knowledge.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}p{0.26\textwidth}p{0.24\textwidth}p{0.43\textwidth}@{}}
\toprule
Quantity & Previous best bound & This paper\\
\midrule
Neurons, node delays & $\widetilde O(T^8\operatorname{poly}(\Delta)\,n)$ \cite{HPP} & $O(T^3+T^2n+Z)$ (Corollary~\ref{cor:sync}, $L=1$)\\
Seconds per phase, node delays & $\widetilde O(T^{10}\log\Delta)$ \cite{HPP} & $O(T^4+T^2\log(\Delta\beta))$ (Corollary~\ref{cor:sync}, $L=1$)\\
Neurons, edge and node delays & none stated & $O(TA^2+TAn+Z)$ (Corollary~\ref{cor:sync})\\
Seconds, edge and node delays & none stated & $O(TA^3+A^2\log(\Delta\beta))$ (Corollary~\ref{cor:sync})\\
Neurons, shared pools & as above & $O(n+T^2A^2)$ for bounded $\Delta$, $\beta$ (Corollary~\ref{cor:pool})\\
Probabilistic gates & up to an error \cite{HPP} & $O(n(\beta+\log\Delta)\log(rn/\varepsilon))$ further neurons (Theorem~\ref{thm:prob})\\
\bottomrule
\end{tabular}
\caption{Bounds for round lengths up to $T$ and edge latencies up to $L$, with $A=T+L-1$ and $Z=A\log(\Delta\beta)+(m+n)(\beta+\log\Delta)$. The $\widetilde O$ of~\cite{HPP} hides factors polylogarithmic in $n$ and in the number of simulated rounds.}\label{tab}
\end{table}

The bound of~\cite{HPP} does not name $\beta$. Every threshold gate of in-degree $\Delta$ has equivalent integer weights of $O(\Delta\log\Delta)$ bits, so $\beta=O(\Delta\log\Delta)$ can be assumed in the comparison.

\paragraph{Idea.} One spike, the \emph{token}, travels around a ring of neurons and gives the time to the whole network. A gate is started by the token and is switched off by its inputs, so it may give a short false signal before it settles. All gates are read only after they have settled. The outputs are the critical part, since a neuron with a self-loop fires at a rate that the adversary controls. Each output has a group of neurons that the token starts one after the other (Figure~\ref{fig:pile}). If they only give false signals, these never meet in one round of the output. If they are to stay on, all of them are on at the end, and their spikes pile up in some round.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.062\textwidth,y=0.42cm,font=\footnotesize]
\foreach \s/\t in {0/a,7.6/b}{
 \begin{scope}[xshift=\s*0.062\textwidth]
  \node[anchor=west,font=\footnotesize\bfseries] at (-0.9,5.6) {\t};
  \draw[-{Stealth[length=4pt]}] (0,-0.2)--(6.7,-0.2) node[below left,yshift=-1pt] {time};
  \foreach \i in {0,...,3} \node[anchor=east] at (-0.1,{4.1-\i}) {$w_{\i}$};
 \end{scope}}
\foreach \i in {0,...,3} \fill[okverm] ({0.4+1.45*\i},{3.8-\i}) rectangle ++(0.55,0.6);
\begin{scope}[xshift=7.6*0.062\textwidth]
 \foreach \i in {0,...,3} \fill[okblue] ({0.4+1.45*\i},{3.8-\i}) rectangle (6.4,{4.4-\i});
 \draw[dashed] (5.35,-0.2)--(5.35,5.0) (5.95,-0.2)--(5.95,5.0);
 \node[anchor=south] at (5.65,4.95) {one round of $u$};
\end{scope}
\end{tikzpicture}
\caption{The neurons that feed an output $u$ are started one after the other. \textbf{a}~The output must stay silent: each $w_j$ gives a short false signal, and a round of $u$ meets at most one of them. \textbf{b}~The output must fire: all $w_j$ stay on, and at the end some round of $u$ collects more than $A$ spikes. The bars show when a neuron is on.}\label{fig:pile}
\end{figure}

\section{Model}\label{sec:model}

Time runs in seconds $0,1,2,\dots$. The rounds of a neuron $v$ are consecutive intervals of seconds that start with second $1$, and every round has between $1$ and $T$ seconds. A spike sent on the edge $(u,v)$ in second $s$ arrives in second $s+\ell(u,v,s)$ with $1\le\ell(u,v,s)\le L$. Self-loops have latency $1$. An adversary chooses the length of every round and the latency of every spike. Neuron $v$ fires in the last second of a round if and only if the total weight that arrives in this round is at least its threshold. Spikes that arrive in the same second add up, also if they come from the same neuron. The neurons that fire in second $0$ are given.
Every neuron is excitatory (outgoing weights $\ge0$) or inhibitory ($\le0$).

For $L=1$ this contains the node-delay model of~\cite{HPP}, in which the rounds of one neuron all have the same length, and for $T=1$ it is the edge-delay model of~\cite{HPP}. Both variants, varying round lengths and both delays together, are named there without a bound. Throughout, $A=T+L-1$ and $G=10A$. The designer knows $T$ and $L$, but not the choices of the adversary.

\section{The synchronizer}\label{sec:sync}

Let $N$ be a synchronous network with neurons $1,\dots,n$, in which the state of $v$ in round $p+1$ is a Boolean function of the states in round $p$. Let $C$ be a circuit of $S$ NOR gates of any fan-in in $d\ge1$ layers, in which a gate $h_v$ computes the complement of the next state of $v$. The gates $h_v$ may lie in any layer, and gates read states and gates of earlier layers.

\begin{theorem}\label{thm:sync}
There is a network $N'$ with
\[20TA^2+10dA+45A+3+2S+(2TA+6)n\]
neurons, among them $u_1,\dots,u_n$, such that for all choices of the adversary there are seconds $0=B_0<B_1<\cdots$ with $B_{p+1}-B_p\le A(20TA^2+10dA+45A)$ for which $u_v$ fires in one of the seconds $B_p,\dots,B_{p+1}-1$ if and only if $v$ fires in round $p$ of $N$.
\end{theorem}

\begin{corollary}\label{cor:sync}
Let $N$ have $n$ threshold gates with $m$ edges, in-degree at most $\Delta\ge2$, and integer weights and thresholds of at most $\beta\ge2$ bits. There is a synchronizer with $O(TA^2+TAn+A\log(\Delta\beta)+(m+n)(\beta+\log\Delta))$ neurons and $O(TA^3+A^2\log(\Delta\beta))$ seconds per phase.
\end{corollary}
\begin{proof}
A gate of in-degree $\delta$ has a circuit of $O((\delta+1)(\beta+\log\Delta))$ NOR gates in $O(\log(\Delta\beta))$ layers: carry-save adders and one parallel-prefix adder of linear size compute the sign of the weighted sum. Summing over all gates gives $S$ and $d$.
\end{proof}

\subsection{Construction}

Put $K=2TA$, $E=G(d+2)$, $H=E+GK+5A$ and $D=H+2G$. Weights that are not named are $0$.
\begin{itemize}
\item \emph{Ring.} Neurons $c_0,\dots,c_{D-1}$ with threshold $1$ and edges $c_a\to c_{a+1}$ (indices modulo $D$) of weight $1$.
\item \emph{Quick gate} with base $q$ (Figure~\ref{fig:gate}): an excitatory neuron $g$ with threshold $1$, a self-loop of weight $1$ and an edge of weight $1$ from $c_q$, and an inhibitory neuron $r$ with threshold $1$, edges of weight $1$ from the inputs and an edge of weight $-2$ to $g$. Its value is the NOR of the inputs.
\item \emph{Layers.} For every $v$ a quick gate $a_v$ with input $u_v$ and base $0$, and a quick gate $b_v$ with input $a_v$ and base $G$. The gates of layer $i$ of $C$ are quick gates with base $G(i+1)$ and read $b_v$ in place of the state of $v$.
\item \emph{Outputs.} For every $v$ an inhibitory neuron $r_v$ with threshold $1$ and an edge of weight $1$ from $h_v$, and neurons $w_{v,0},\dots,w_{v,K-1}$ with threshold $1$, a self-loop of weight $1$, an edge of weight $1$ from $c_{E+G+Gj}$ to $w_{v,j}$, an edge of weight $-2$ from $r_v$, and an edge of weight $1$ to $u_v$. The neuron $u_v$ has threshold $A+1$ and a self-loop of weight $A+1$.
\item \emph{Resets.} Inhibitory neurons with threshold $1$: $k_0$ with an edge of weight $1$ from $c_E$ and edges of weight $-(A+1)$ to all $u_v$; $k_1$ with an edge of weight $1$ from $c_H$ and edges of weight $-2$ to all $w_{v,j}$; $k_2$ with an edge of weight $1$ from $c_{H+G}$ and edges of weight $-2$ to the neuron $g$ of every quick gate.
\item \emph{Start.} In second $0$ the neuron $c_0$ fires, $u_v$ fires if $v$ fires in round $0$ of $N$, and no other neuron fires.
\end{itemize}
The ring has $D=20TA^2+10dA+45A$ neurons. There are $3$ resets, $2(S+2n)$ neurons in quick gates and $K+2$ further neurons for every $v$, which gives the size.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize,n/.style={circle,draw,minimum size=8mm,inner sep=0pt},e/.style={-{Stealth[length=4pt]},semithick}]
\node[n] (c) at (0,0) {$c_q$};
\node[n] (g) at (3.2,0) {$g$};
\node[n,draw=okverm] (r) at (3.2,-1.9) {$r$};
\node[n] (i1) at (0,-1.4) {$x_1$};
\node[n] (i2) at (0,-2.6) {$x_2$};
\draw[e] (-1.5,0)--(c); \node[anchor=south] at (-1.1,0.05) {ring};
\draw[e] (c)--node[above] {$1$} (g);
\draw[e] (i1)--node[above] {$1$} (r);
\draw[e] (i2)--node[below] {$1$} (r);
\draw[e,okverm,dashed] (r)--node[right] {$-2$} (g);
\draw[e] (g) to[out=125,in=55,looseness=6] node[above] {$1$} (g);
\draw[e] (g)--(5.4,0); \node[anchor=west] at (5.45,0) {NOR of $x_1,x_2$};
\end{tikzpicture}
\caption{A quick gate with two inputs. The token starts $g$, which then keeps itself on. If an input is on, the inhibitory neuron $r$ (dashed edge) switches $g$ off shortly afterwards.}\label{fig:gate}
\end{figure}

\subsection{Basic facts}

A spike sent in second $s$ arrives up to second $s+L$, in a round that ends at most $T-1$ seconds later. So a neuron that is made to fire by a single spike fires between $1$ and $A$ seconds after the sender, and the token makes each step of the ring in $1$ to $A$ seconds. We write $\T(a)$ for the second in which $c_a$ fires in the turn considered.

A neuron with a self-loop receives exactly one spike of its own in the round after a round in which it fired. We call $g$, $w_{v,j}$ or $u_v$ \emph{on} from second $s$ to second $s'$ if it fires in $s$ and at the end of each of its rounds that end up to $s'$. Then it fires at least once in any $T$ consecutive seconds of this time. It is \emph{off} if it does not fire. Only the token switches on a quick gate or a $w_{v,j}$, and only a round in which more than $A$ spikes of neurons $w_{v,j}$ arrive switches on $u_v$.

\begin{lemma}\label{lem:gate}
Let $g$ be a quick gate, or a neuron $w_{v,j}$ with $r_v$ in place of $r$, with base $q$, and let $g$ be off up to second $\T(q)$.
\begin{enumerate}[(a)]
\item If no spike of $r$ or of a reset arrives at $g$ from the beginning of the round in which the spike of the ring arrives up to second $s$, then $g$ is on from some second $\le\T(q)+A$ up to second $s$.
\item If an input fires in one of the seconds $\T(q)+L,\dots,\T(q)+A$, then $g$ fires in this turn at most in the seconds $\T(q)+1,\dots,\T(q)+3A$. We say that $g$ \emph{flickers}.
\end{enumerate}
\end{lemma}
\begin{proof}
Part (a) is clear. In (b) the neuron $r$ fires in some second $s'$ with $\T(q)+L<s'\le\T(q)+2A$, and its spike arrives at $g$ in some second $s''$ with $\T(q)+L<s''\le\T(q)+2A+L$. The only spike of the ring arrives up to second $\T(q)+L$. In the round of $g$ that contains $s''$ at most one spike of $g$ itself and one of the ring arrive, so the weight is at most $0$ and $g$ does not fire at its end. After that no spike of the ring and no own spike arrives, and $g$ stays off. This round ends up to second $\T(q)+3A$.
\end{proof}

The spikes of a flickering $g$ make inhibitory neurons fire up to second $\T(q)+4A$, and the spikes of these arrive in rounds that end up to second $\T(q)+5A$. We call these spikes the \emph{consequences} of the flicker.

\subsection{Proof of Theorem~\ref{thm:sync}}

\emph{Invariant.} In second $\T(0)$ of turn $p=0,1,2,\dots$: $u_v$ is on if $v$ fires in round $p$ of $N$, and otherwise off; all quick gates and all $w_{v,j}$ are off; no spike of a neuron that is off, of a neuron $r$ caused by such a neuron, or of a reset is still to arrive or lies in a round that has not ended. This holds for $p=0$. Let it hold for $p$.

\emph{Copies.} The $u_v$ do not change before second $\T(E)$. If $u_v$ is on, it fires in one of the $T$ consecutive seconds $\T(0)+L,\dots,\T(0)+A$. So $a_v$ flickers and stays off for the rest of the turn. The consequences are over in second $\T(0)+5A$, before the round of $b_v$ begins in which the spike of $c_G$ arrives, so $b_v$ is on until $k_2$ acts. If $u_v$ is off, $a_v$ is on from some second $\le\T(0)+A$ at least until second $\T(E+G)$, since $u_v$ is not switched on before. So $b_v$ flickers and stays off for the rest of the turn. In both cases $b_v$ has the value of the state of $v$.

\emph{Circuit.} By induction over the layers, a gate of $C$ with base $q$ and value $1$ is on from some second $\le\T(q)+A$ until $k_2$ acts, and with value $0$ it flickers. Its inputs have bases of at most $q-G$. An input with value $1$ is on from some second before $\T(q)$, so (b) applies. If all inputs have value $0$, the consequences of their flickers are over in second $\T(q)-5A$, before the round begins in which the spike of the ring arrives, and (a) applies.

\emph{Old states.} The spike of $k_0$ arrives at $u_v$ up to second $\T(E)+A+L$, and no spikes of neurons $w_{v,j}$ arrive then. If $u_v$ is on, the weight in this round is $(A+1)-(A+1)=0$, so $u_v$ is off after that. All consequences of the old states are over in second $\T(E)+4A$.

\emph{New state $0$.} Then $h_v$ is on during all bases $E+G+Gj$, and all $w_{v,j}$ flicker. Their spikes arrive at $u_v$ in the seconds $\T(E+G+Gj)+2,\dots,\T(E+G+Gj)+3A+L$. For different $j$ these ranges are more than $T$ seconds apart, so a round of $u_v$ contains spikes of at most one $w_{v,j}$. The spikes that arrive in one round were sent in at most $T+L-1=A$ different seconds, and $w_{v,j}$ sends at most one in each second. So at most $A$ of them arrive, and $u_v$ stays off.

\emph{New state $1$.} Then $h_v$ flickers with a base of at most $E-G$. By (a) all $w_{v,j}$ are on from second $Z=\T(E+GK)+A$ until $k_1$ acts, which is after second $\T(H)\ge\T(E+GK)+5A$. Let $M$ be the smallest multiple of $T$ with $M>L$. Then $M\le A+1\le2A$. In the seconds $Z+1,\dots,Z+M$ each $w_{v,j}$ fires at least $M/T$ times. These at least $KM/T=2AM$ spikes arrive in the seconds $Z+2,\dots,Z+M+L$, which meet at most $M+L-1<2M$ rounds of $u_v$. So more than $A$ of them arrive in one round, and $u_v$ fires up to second $Z+M+A\le Z+3A$, or it has fired before. Its self-loop keeps it on.

\emph{End of the turn.} No spike of $k_1$ arrives before second $\T(H)+1>Z+M$. The $w_{v,j}$ are off after second $\T(H)+2A$, and their last spikes lie in rounds of $u_v$ that end up to second $\T(H)+3A$. The $u_v$ that are on stay on, and the others stay off. In the same way $k_2$ switches off all quick gates up to second $\T(H+G)+2A$, and all consequences are over in second $\T(H+G)+4A<\T(D)$. So the invariant holds for turn $p+1$.

\emph{Phases.} For $p\ge1$ let $B_p$ be the second in which the token is at position $E+G$ for the $p$-th time. Here $u_v$ is off from second $\T(E)+2A<\T(E+G)$ on until it is switched on. So $u_v$ fires in phase $p$ if and only if $v$ fires in round $p$. The token makes $D$ steps in a phase, each in at most $A$ seconds.\qed

\paragraph{One starter.} In~\cite{HPP} a single starter neuron begins the simulation. One more neuron is enough for this: it fires only in second $0$ and has an edge of weight $1$ to $c_0$ and edges of weight $A+1$ to the $u_v$ that are on in round $0$. These fire for the first time in some of the seconds $1,\dots,A$, so each such $u_v$ fires in one of the seconds $\T(0)+L,\dots,\T(0)+A$, and the proof does not change.

\section{Outputs that share a pool}\label{sec:pool}

The network of Theorem~\ref{thm:sync} has about $2TA$ neurons for every output. Now $k$ outputs take turns and share them.

\begin{theorem}\label{thm:pool}
Let $1\le k\le n$. There is a network with the property of Theorem~\ref{thm:sync}, except that the states of round $0$ are given by further neurons $\mathrm{st}_v$, with $O(T^2A^2(1+n/k)+n+S+Ad)$ neurons and phases of $O(k(RTA^3+A^2d))$ seconds, where $R=O(1+\log k/\log(T+L))$.
\end{theorem}

\begin{corollary}\label{cor:pool}
In the setting of Corollary~\ref{cor:sync} there is for every $k$ with $1\le k\le n$ a synchronizer with $O(T^2A^2(1+n/k)+A\log(\Delta\beta)+(m+n)(\beta+\log\Delta))$ neurons and $O(k(RTA^3+A^2\log(\Delta\beta)))$ seconds per phase. For bounded $\Delta$ and $\beta$ and $k=n$ these are $O(n+T^2A^2)$ neurons.
\end{corollary}

For $n\ge T^2A^2$ the last bound is $O(n)$, which is the optimal order, since a synchronizer contains the $n$ neurons of $N$. Compared with Corollary~\ref{cor:sync}, neurons are saved in order only if $k$ and $n$ are both larger than $TA$ in order, and phases are longer by a factor of $O(kR)$.

\paragraph{Construction.} The \emph{slot} of $v\in\{0,\dots,n-1\}$ is $v\bmod k$, and its \emph{group} is $\lfloor v/k\rfloor$. Let $R\ge2$ be the smallest integer for which there is a prime $q'$ with $Q\le q'<2Q$ and $q'^R\ge k$, where $Q=2RTA$. A pool has the neurons $w_{c,y}$ with $0\le c<Q$ (the column) and $0\le y<q'$. Assign to the slots $j$ different polynomials $f_j$ of degree less than $R$ over the field with $q'$ elements, and let $P_j=\{(c,f_j(c)):0\le c<Q\}$. Then $P_j$ has one neuron in each column, and $|P_i\cap P_j|\le R-1$ for $i\ne j$. Every group has its own pool, and $P(v)$ is the copy of $P_j$ in the pool of the group of $v$, where $j$ is the slot of $v$.

Let $e=d+2$, $X=G(e+2)$, $H=G(Q+4)+5A$, $Y=\max(H,X+G)+G$ and $D=Y+G$. The ring has $D$ neurons. The gates of Table~\ref{tab:gates} are quick gates; the circuit $C$ reads $c1_v$ in place of the state of $v$. The output $u_v$ has threshold $RA+1$, edges of weight $1$ from the $Q$ neurons of $P(v)$, and no self-loop. The resets have weight $-2$ and act on the neurons $g$: $k_0$ (from $c_X$) on all $s_i$ and $\mathrm{st}_v$, $k_1$ (from $c_H$) on all pool neurons, and $k_2$ (from $c_Y$) on all other gates of the table. In second $0$ the neurons $c_0$, $s_0$ and the $\mathrm{st}_v$ with $v$ firing in round $0$ fire.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}p{0.2\textwidth}p{0.25\textwidth}p{0.13\textwidth}p{0.33\textwidth}@{}}
\toprule
Gate & Inputs & Base & Value in a turn with slot $j$\\
\midrule
$t0_i,\ t1_i,\ t2_i$ & $s_i,\ t0_i,\ t1_i$ & $0,\ G,\ 2G$ & $t1_i$: $i=j$; $t0_i,t2_i$: $i\ne j$\\
$c0_v,\ c1_v,\ c2_v$ & $\mathrm{st}_v,\ c0_v,\ c1_v$ & $0,\ G,\ 2G$ & $c1_v$: state of $v$; $c0_v,c2_v$: complement\\
layer $i$ of $C$ & $c1_v$, gates of $C$ & $G(1+i)$ & as in $C$\\
$a_v$ & $t2_i$ for the slot $i$ of $v$, $c2_v$ & $3G$ & $v$ has slot $j$ and state $1$\\
$o_b$, $b$ in a pool & all $a_v$ with $b\in P(v)$ & $4G$ & complement of $w_b$\\
$w_b$, $b$ in column $c$ & $o_b$ & $5G+Gc$ & some $v$ of the group has slot $j$, state $1$ and $b\in P(v)$\\
$g1_v$ & $t2_{k-1}$, $h_v$ & $Ge$ & $j=k-1$ and the next state is $1$\\
$g2_v$ & $t1_{k-1}$, $c2_v$ & $Ge$ & $j\ne k-1$ and the state is $1$\\
$g3_v$ & $g1_v$, $g2_v$ & $G(e+1)$ & complement of the new content of $\mathrm{st}_v$\\
$s_i$ & $t2_{i-1}$ (modulo $k$) & $X+G$ & $i=j+1$ modulo $k$\\
$\mathrm{st}_v$ & $g3_v$ & $X+G$ & new content\\
\bottomrule
\end{tabular}
\caption{The quick gates of the network with shared pools, for $0\le i<k$.}\label{tab:gates}
\end{table}

\paragraph{Size.} There are $D+3+8k+17n+2S+4q'Q\lceil n/k\rceil$ neurons. If $R=2$, then $Q=4TA$. If $R\ge3$, then $R-1$ was not enough: for $Q'=2(R-1)TA$ there is a prime $q''\ge Q'$ with $k>q''^{R-1}\ge Q'^2\ge\frac49Q^2$. So $Q^2=O(k+T^2A^2)$, and the pools have $O((k+T^2A^2)(1+n/k))=O(n+T^2A^2(1+n/k))$ neurons. The ring has $O(AQ+Ad)$ neurons, and $AQ\le Q^2$. For $R\ge3$ also $(4TA)^{R-1}<k$, which gives the bound on $R$.

\begin{proof}[Proof of Theorem~\ref{thm:pool}]
\emph{Invariant.} At the start of turn $\tau$, with $j=\tau\bmod k$ and $p=\lfloor\tau/k\rfloor$: $s_j$ is on and the other $s_i$ are off; $\mathrm{st}_v$ is on if $v$ fires in round $p$ of $N$, and otherwise off; all other gates are off; and no consequences of gates that are off, and no spikes of resets, are left.

\emph{First gates.} An $s_i$ or $\mathrm{st}_v$ that is on stays on at least until second $\T(2G)$, since a spike that switches it off comes from $t2_{i-1}$ (base $2G$), $g3_v$ (base $G(e+1)$) or $k_0$. One that is off stays off until second $\T(X+G)$. By Lemma~\ref{lem:gate}, $t0_i$ flickers for $i=j$ and is on for $i\ne j$ at least up to second $\T(X+G)$, and $c0_v$ flickers if the state is $1$ and is on up to this second if it is $0$.

\emph{Other gates.} Every other gate that is reset by $k_2$ has the value of Table~\ref{tab:gates}: with value $1$ it is on from some second $\le\T(a)+A$ until $k_2$ acts, and with value $0$ it flickers, where $a$ is its base. This follows in increasing order of the bases as in the proof of Theorem~\ref{thm:sync}, since all inputs have bases of at most $a-G$. In particular $t1_i$ and $c1_v$ do not depend on what $t0_i$, $c0_v$, $s_i$ and $\mathrm{st}_v$ do after second $\T(G)+A$. In the same way $w_b$ is on from some second $\le\T(5G+Gc)+A$ until $k_1$ acts if it has value $1$, and otherwise it flickers. At most one $v'$ in a group has slot $j$, so the pool neurons with value $1$ are those of $P(v')$ if $v'$ exists and has state $1$, and there are none otherwise.

\emph{Outputs.} Let $v$ have slot $j$ and state $1$. All $Q$ neurons of $P(v)$ are on from second $Z=\T(G(Q+4))+A$ until $k_1$ acts after second $\T(H)\ge\T(G(Q+4))+5A$. With $M$ as in the proof of Theorem~\ref{thm:sync}, at least $QM/T=2RAM$ spikes arrive in fewer than $2M$ rounds of $u_v$, so more than $RA$ of them arrive in one round, and $u_v$ fires.
Let $v$ have another slot or state $0$. At most $R-1$ neurons of $P(v)$ have value $1$, and in each round of $u_v$ at most $A$ spikes of each of them arrive. The flickering neurons of $P(v)$ lie in different columns, so at most one of them has spikes in the same round of $u_v$, again at most $A$. So at most $RA$ spikes arrive in one round, and $u_v$ does not fire.

\emph{New contents.} After $k_0$ has acted, all $s_i$ and $\mathrm{st}_v$ are off, with all consequences over in second $\T(X)+4A$. Their inputs $t2_{i-1}$ and $g3_v$ keep their values until $k_2$ acts, after second $\T(Y)\ge\T(X+2G)$. So $s_{j+1}$ (index modulo $k$) and the $\mathrm{st}_v$ with new content $1$ are on from second $\T(X+G)+A$ to the end of the turn, and the others flicker. The new content is the next state if $j=k-1$, and the old state otherwise.

\emph{End of the turn.} The last spikes of the pools lie in rounds that end up to second $\T(H)+3A<\T(Y)$, and all consequences of the gates reset by $k_2$ are over in second $\T(Y)+4A<\T(D)$. So the invariant holds for turn $\tau+1$. Let $B_p$ be the second in which turn $pk$ starts. Every slot occurs once in a phase, and a phase has $kD$ steps of the token.
\end{proof}

\section{Probabilistic gates}\label{sec:prob}

A \emph{probabilistic threshold gate} with potential $s$ (weighted sum minus threshold) fires with probability $\sigma(s)=1/(1+e^{-s})$, independently of all other gates and rounds.

\begin{theorem}\label{thm:prob}
Let $N$ have $n$ probabilistic threshold gates with $m$ edges and in-degree at most $\Delta\ge2$, whose weights and thresholds are integer multiples $\eta z$ of a common unit $\eta>0$ with $z$ of at most $\beta\ge2$ bits. Let $r\ge1$, $0<\varepsilon<1$ and $\kappa=\lceil\log_2(2rn/\varepsilon)\rceil$. There is a network with $O(n\kappa(\beta+\log\Delta))$ neurons more than in Corollary~\ref{cor:sync}, and with the same bound on the seconds per phase, such that the firing pattern of $u_1,\dots,u_n$ in the phases $0,\dots,r$ and that of $N$ in the rounds $0,\dots,r$ have a joint distribution in which they agree with probability at least $1-\varepsilon$. The adversary may base its choices on everything that happened before.
\end{theorem}

The first step builds the gate from independent bits.

\begin{lemma}\label{lem:digits}
Let $q=e^{-\eta}$, and let $b_0,\dots,b_{B-1},b^*$ be independent bits with $P(b_i=1)=\sigma(-2^i\eta)$ and $P(b^*=1)=q^{2^B}$. For every integer $a$ with $0\le a<2^B$ the event ``$b^*=1$ or $\sum_i2^ib_i\ge a$'' has probability $e^{-\eta a}$.
\end{lemma}
\begin{proof}
Let $P(X=x)=(1-q)q^x$ for $x\ge0$, and write $X=Y+2^BU$ with $0\le Y<2^B$. Then $P(Y=y,U=z)=(1-q)q^yq^{2^Bz}$, so $Y$ and $U$ are independent and $P(U\ge1)=q^{2^B}$. Moreover $P(Y=y)$ is proportional to the product of $q^{2^i}$ over the binary digits $i$ of $y$ that are $1$. So the digits of $Y$ are independent, and digit $i$ is $1$ with probability $q^{2^i}/(1+q^{2^i})=\sigma(-2^i\eta)$. The event is $X\ge a$, which has probability $q^a$.
\end{proof}

\begin{lemma}\label{lem:race}
Let $f_1,g_1,f_2,g_2,\dots$ be independent bits with $P(f_i=1)=\frac12$ and $P(g_i=1)=p\in(0,1]$. Let $i$ be the first index with $f_i=1$ or $g_i=1$, and let $y=1-f_i$. Then $P(y=1)=p/(1+p)$ and $P(i>\kappa)\le2^{-\kappa}$.
\end{lemma}
\begin{proof}
Each index ends the process with $y=0$ with probability $\frac12$ and with $y=1$ with probability $\frac p2$. So $P(y=1)=\frac p2/(\frac12+\frac p2)$ and $P(i>\kappa)=(\frac{1-p}2)^\kappa$.
\end{proof}

\paragraph{Circuit of a gate.} Let the potential be $s=\eta a'$ and $a=|a'|$, so $a<2^B$ for $B=\beta+\lceil\log_2(\Delta+1)\rceil$. Take $\kappa$ independent copies of the bits of Lemma~\ref{lem:digits} and of a fair bit $f_i$, and let $g_i$ be the event of Lemma~\ref{lem:digits} in copy $i$. Then $p=e^{-|s|}$, and Lemma~\ref{lem:race} gives $y$ with $P(y=1)=\sigma(-|s|)$, where we put $y=0$ if no index up to $\kappa$ ends the process. The new state is $y$ if $s<0$, and $1-y$ if $s\ge0$. All copies share the computation of $a'$. Each comparison takes $O(B)$ gates, and the first index is found with $O(\kappa)$ NOR gates of unbounded fan-in in $O(1)$ layers. So the circuit has $O((m+n+n\kappa)(\beta+\log\Delta))$ gates in $O(\log(\Delta\beta))$ layers and reads $J=n\kappa(B+2)$ random bits.

\paragraph{Random bits in the network.} For every random bit with probability $\sigma(\lambda)$ we add to the network of Theorem~\ref{thm:sync} a probabilistic neuron $\rho$ with threshold $\omega-\lambda$ and an edge of weight $\omega$ from $c_0$, and a neuron $x_\rho$ with threshold $1$, a self-loop of weight $1$, an edge of weight $1$ from $\rho$ and an edge of weight $-2$ from $k_2$. The circuit reads $x_\rho$.

\begin{proof}[Proof of Theorem~\ref{thm:prob}]
Exactly one spike of $c_0$ arrives at $\rho$ in each turn. At the end of this round the potential of $\rho$ is $\lambda$, so it fires with probability $\sigma(\lambda)$, whatever happened before. This holds for every adversary, since its choices depend on the past only. So the bits of all $\rho$ in all turns are independent.

Suppose that up to the end of phase $r$ no $\rho$ fires in a round without a spike of $c_0$. If $\rho$ fires in a turn, then $x_\rho$ is on from some second $\le\T(0)+2A$ until $k_2$ acts, and otherwise it is off in the whole turn. The first layer of the circuit has base $2G=20A$, so the $x_\rho$ behave as the proof of Theorem~\ref{thm:sync} requires of inputs of gates, and $k_2$ switches them off together with the quick gates. So this proof holds with the values of the $x_\rho$ in turn $p$ as additional inputs.

In a round without a spike of $c_0$ a neuron $\rho$ fires with probability less than $e^{\lambda-\omega}$. There are at most $J(r+1)AD$ such rounds up to the end of phase $r$, and $J$ and $D$ do not depend on $\omega$. If $\omega$ is the largest $\lambda$ plus $\ln(2J(r+1)AD/\varepsilon)$, then with probability at least $1-\varepsilon/2$ no $\rho$ fires in such a round. The bound $\kappa$ changes a state in $r$ rounds of $n$ gates with probability at most $rn2^{-\kappa}\le\varepsilon/2$. Let the gate $v$ of $N$ use in round $p+1$ the bits of turn $p$, and further independent bits if its process does not end within $\kappa$ steps. By Lemmas~\ref{lem:digits} and~\ref{lem:race} this gives the right distribution for $N$, and the two patterns agree if neither error occurs.
\end{proof}

The same bits can be used in the network of Theorem~\ref{thm:pool}, where only those of the last turn of a phase enter new states. A phase then has $kD$ steps in place of $D$, which changes only $\omega$.

\paragraph{Real weights.} Let the weights and thresholds be real with absolute values of at most $U$. Rounding them to multiples of $\eta=\varepsilon/(rn(\Delta+1))$ changes every potential by at most $(\Delta+1)\eta/2$ and every firing probability by at most $(\Delta+1)\eta/8$. This adds at most $\varepsilon/8$ to the error, with $\beta=O(\log(U\Delta rn/\varepsilon))$.

\section{Numerical checks and scope}\label{sec:scope}

The scripts in~\cite{REPO} build the networks for small random Boolean networks, check the number of neurons, and compare several phases with the synchronous run for many choices of round lengths and latencies. They cover $T\le5$ for $L=1$, $T,L\le3$ for Theorem~\ref{thm:sync}, and $T,L\le2$ with $R=2$ for Theorem~\ref{thm:pool}. For Theorem~\ref{thm:prob} they run the network with random bits and compute the probabilities of the two lemmas exactly for small parameters. If the neurons $w_{v,j}$ all start together, or if there are only $A+1$ of them, the outputs are wrong in a part of the runs.

The theorems are proved in this paper and are not formalized. The constants, such as $10$ in $G$, are not optimized. For bounded $\Delta$ and $\beta$, Corollary~\ref{cor:pool} has optimal order in the number of neurons for $n\ge T^2A^2$; we do not know the optimal order in the other ranges.

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and the checking rules, reviewed the claims, and is responsible for the content.

\end{document}